\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={Commutators of order extensions: integral Jordan forms and norm asymptotics for divisibility},pdfauthor={Muhamad Wakid}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\newcommand{\K}{\mathcal K}
\newcommand{\Z}{\mathbb Z}
\DeclareMathOperator{\rank}{rank}
\newcommand{\Q}{\mathbb Q}
\newcommand{\un}{\mathrel{\mid^{*}}}
\newcommand{\Du}{\Delta_N^{*}}
\newcommand{\Bu}{B_N^{*}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\idx}{\operatorname{ind}}
\allowdisplaybreaks[2]
\title{Commutators of order extensions\\[3pt]\large Integral Jordan forms and norm asymptotics for divisibility}
\author{Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}}
\date{}
\begin{document}
\lefthyphenmin=3\relax\righthyphenmin=3\relax
\maketitle
\begin{abstract}
Let $D$ and $Z$ be the zeta matrices of divisibility and the usual order on
$\{1,\ldots,N\}$. We conjugate $DZ-ZD$ and $DZD^{-1}Z^{-1}-I$ over
the integers to the same partial permutation matrix, with arrows
$a\mapsto 2a+1$. This determines their Jordan blocks over every field.
For the additive commutator, the squared Frobenius and spectral norms
both equal $\zeta(2)N^3/3-N^2\log^2 N/2+O(N^2\log N)$.
The multiplicative case has a different leading constant governed by
consecutive totient differences. For both matrices, each fixed
singular value after the first has order $N$. For unitary divisibility
inside divisibility, Stirling numbers describe the powers of the
shifted multiplicative commutator. In characteristic zero the two
nilpotency indices coincide. In fixed prime characteristic $p$ the
multiplicative index stabilizes at $p$, while the additive index has
order $\sqrt{\log N/\log\log N}$. We determine the additive index
exactly in characteristic two.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 15A20, 06A11. Secondary 11A25, 15A60.\par
\par}

\section{Introduction}
On $[N]=\{1,\ldots,N\}$ let $D_{ac}=\ind_{a\mid c}$ and
$Z_{ac}=\ind_{a\le c}$. We compare
\[
 \Delta_N=DZ-ZD,\qquad \K_N=DZD^{-1}Z^{-1},\qquad B_N=\K_N-I.
\]
The first row of $B_N$ contains the differences
$\varphi(c)-\varphi(c-1)$ for $c\ge2$, where $\varphi$ is Euler's
totient. Yet its entire Jordan structure is determined by a simple
rule. In row $a$ of either $\Delta_N$ or $B_N$, the first nonzero
entry is a one in column $2a+1$, provided that column exists.
Rows with $2a+1>N$ vanish.

\begin{theorem}[Common integral form]\label{main}
For $A=\Delta_N$ or $B_N$ there exists an upper unitriangular integer
matrix $U_A$ such that
\[
 U_A A U_A^{-1}=S_N,\qquad (S_N)_{ac}=\mathbf 1_{c=2a+1}.
\]
In particular, over every field and for every $k\ge0$,
\[
 \rank A^k=\max\{0,\lfloor (N+1)/2^k\rfloor-1\}.
\]
\end{theorem}

The relation $B_N=\Delta_ND^{-1}Z^{-1}$ gives $\rank B_N=\rank\Delta_N$.
Higher powers require a separate argument. Section~\ref{sec:general}
gives two examples on six points where even the nilpotency indices
differ. Sections~\ref{sec:arithmetic} and~\ref{jordan} derive the arithmetic
entries and construct integral Jordan bases by following the leading
entries along disjoint paths. The longest path starts at $1$ and visits
$3,7,15,\ldots$, giving index $\lfloor\log_2(N+1)\rfloor$.

Section~\ref{norms} compares the singular values. For each matrix the leading
singular value has order $N^{3/2}$, and every subsequent singular value
of fixed index has order $N$.

Section~\ref{sec:tower} replaces the two orders by unitary divisibility
and divisibility. New prime squares control the nilpotency indices.
In characteristic zero both indices equal one plus the largest number
of distinct primes whose squared product is at most $N$. In prime
characteristic the multiplicative index stabilizes. To determine the
growth of the additive index, we express certain entries as permanents
and use a cyclic permutation of prime factors to restrict the exponents
in the first nonzero column of each power (Theorem~\ref{modp}).

\section{Order extensions and commuting pairs}\label{sec:general}
Let $R$ be a nonzero commutative ring with identity. We interpret integer
counts in $R$ via the canonical map from $\Z$. For a locally finite poset
$P$ on $X$, the incidence algebra $I(P)$ consists of $R$-valued functions
on comparable pairs $x\preceq_P z$, with convolution
\[
 (fg)(x,z)=\sum_{x\preceq_P y\preceq_P z} f(x,y)g(y,z).
\]
Write $\delta$ for the identity, $\zeta_P$ for the constant function one on
these pairs and $\mu_P$ for its inverse. See Rota~\cite{Rota1964}.

\begin{definition}[Order extension]
We write $P\hookrightarrow Q$ if $P,Q$ are orders on $X$, $Q$ is locally
finite and $x\preceq_P y$ implies $x\preceq_Q y$.
\end{definition}
Every $P$-interval lies in the corresponding finite $Q$-interval. Extension
by zero gives a unital embedding $I(P)\hookrightarrow I(Q)$, since a
nonzero convolution summand for two extended functions requires
$x\preceq_P y\preceq_P z$. Throughout we assign zero to entries outside
the relevant order relation.

A zero-diagonal function $H$ satisfies $H^k(x,z)=0$ whenever $k$ exceeds
the maximum number of strict steps in $[x,z]_Q$. Global nilpotence can
fail, as the forward shift on the positive integers shows. The intervalwise
statement suffices to invert any $\delta+H$ by the geometric series.

For a fixed extension define
\begin{align*}
 T_L&=\mu_Q\zeta_P, & T_R&=\zeta_P\mu_Q,\\
 \Delta&=\zeta_P\zeta_Q-\zeta_Q\zeta_P, &
 \K&=\zeta_P\zeta_Q\mu_P\mu_Q.
\end{align*}
Cancellation gives
\begin{equation}\label{eq:K-Delta}
 B:=\K-\delta=\Delta\mu_P\mu_Q,\qquad
 T_LT_R^{-1}=\mu_Q\K\zeta_Q .
\end{equation}
We call the extension \emph{flat} if $\Delta=0$. Equivalently,
$\K=\delta$ or $T_L=T_R$.

\begin{proposition}[Interval counts]\label{prop:covers}
For $x\preceq_Q z$,
\[
 \Delta(x,z)=\#\{y\in[x,z]_Q:x\preceq_P y\}
             -\#\{y\in[x,z]_Q:y\preceq_P z\}.
\]
Both $\Delta$ and $B$ vanish on the diagonal and on all covers of $Q$.
\end{proposition}
\begin{proof}
The two counts are the two convolution products. On a cover, each
count is $1+\ind_{x\preceq_P z}$. On the diagonal both equal one.
Equation~\eqref{eq:K-Delta} transfers these zeros to $B$, since a cover
interval has only its two endpoints.
\end{proof}

For finite nonempty $Q$, let $h(Q)$ be the maximum number of elements
in a chain. Its maximum length in strict steps is $h(Q)-1$.
Write $\idx A=\min\{k\ge1:A^k=0\}$.

\begin{corollary}[Sharp height bound]\label{cor:nilpotency}
For either $A=\Delta$ or $A=B$, one has $\idx A\le\lceil h(Q)/2\rceil$.
Both matrices attain this bound at every height.
\end{corollary}
\begin{proof}
A nonzero entry of $A^k$ requires $k$ consecutive intervals each
containing at least two strict steps. Thus $2k\le h(Q)-1$.
For sharpness let $Q=[h]$ with its usual order and take as the only
strict relations of $P$ the pairs $2j-1\prec_P 2j$ with $2j\le h$.
For odd $i$ with $i+2\le h$, Proposition~\ref{prop:covers} and~\eqref{eq:K-Delta} give $A(i,i+2)=1$. For $k=\lfloor(h-1)/2\rfloor$
the only contributing path from $1$ to $2k+1$ takes steps of two.
Hence $A^k(1,2k+1)=1$, also when $k=0$.
\end{proof}

\begin{proposition}[Different indices on six points]\label{six}
For the usual order $Q$ on $[6]$, both $(\idx\Delta,\idx B)=(3,2)$
and $(2,3)$ occur over every nonzero commutative ring with identity.
\end{proposition}
\begin{proof}
Let $P_1$ be the disjoint union of the chain $1\prec2\prec4$, the singleton $3$, and $5\prec6$.
Let $P_2$ consist of the chains $1\prec2\prec4$ and $3\prec5\prec6$.
Write $E_{ij}$ for the elementary matrix with a single one in position
$(i,j)$. With $Z=\zeta_Q$, the respective matrices $\zeta_P-I$ are
\[
 X_1=E_{12}+E_{14}+E_{24}+E_{56},\qquad X_2=X_1+E_{35}+E_{36}.
\]
Using $\Delta=X_i Z-ZX_i$ and
$B=\Delta(I-X_i+X_i^2)Z^{-1}$, where $Z^{-1}$ has diagonal one and
first superdiagonal $-1$ with all other entries zero, gives
\[
 (\Delta^2,B^2)=
 \begin{cases}
 (-E_{16},0)&\text{for }P_1,\\
 (0,E_{16})&\text{for }P_2 .
 \end{cases}
\]
Indeed only positions $(1,5),(1,6),(2,6)$ can survive squaring.
In both examples $\Delta(1,3)=B(1,3)=1$. The cubes vanish by
Corollary~\ref{cor:nilpotency}.
\end{proof}

\begin{theorem}[Flatness on a chain]\label{thm:flatness}
Let $Q$ be the usual order on $\Z_{\ge1}$ or $[n]$, and let
$P\hookrightarrow Q$. The pair is flat precisely when
\[
 x\preceq_P y\quad\Longleftrightarrow\quad y-x\in\Sigma
\]
for an additive submonoid $\Sigma\subseteq\Z_{\ge0}$ in the infinite
case. In the finite case take $0\in\Sigma\subseteq\{0,\ldots,n-1\}$
with $a+b\in\Sigma$ whenever $a,b\in\Sigma$ and $a+b<n$.
\end{theorem}
\begin{proof}
Let $J(x,y)=\ind_{y=x+1}$. Since $\mu_Q=\delta-J$, commuting with
$\zeta_Q$ is equivalent to commuting with $J$. For $x<y$ this means
\[
 \zeta_P(x,y-1)=\zeta_P(x+1,y).
\]
Thus $\zeta_P$ is upper triangular Toeplitz. Taking
$\Sigma=\{d:1\preceq_P 1+d\}$ now gives the assertion. Reflexivity
puts $0$ in $\Sigma$, and transitivity imposes closure under all sums
that fit on the chain. Conversely these conditions define an order
with constant diagonals, so its zeta matrix commutes with $J$.
\end{proof}

This is the shift centralizer argument for a single Jordan block in
the finite case. The resulting orders are restrictions of semigroup
orders of the type studied in~\cite{Chap,CGMR}. Indeed, for a finite
chain the submonoid generated by $\Sigma$ introduces no new differences
below $n$. See also Cheon et al.~\cite[Sec.~4]{Cheon} for Toeplitz
posets. Theorem~\ref{thm:flatness} identifies the commutation condition
for a given labelling.

\section{Arithmetic entries}\label{sec:arithmetic}
We now take $P$ to be divisibility and $Q$ the usual order on the
positive integers. Write $D=\zeta_P$ and $Z=\zeta_Q$, suppressing the
truncation size. All intervals with endpoints in $[N]$ remain unchanged
under truncation. Let $\mu$ be the classical M\"obius function and put
\[
 M(x)=\sum_{1\le j\le x}\mu(j),\qquad
 \tau_{\ge a}(n)=\#\{d\mid n:d\ge a\}.
\]
For $a,n\ge1$ set
\[
 \Phi_a(n)=\#\{1\le j\le n/a:\gcd(j,n)=1\}.
\]
Set $\tau_{\ge a}(0)=\Phi_a(0)=0$, $\tau=\tau_{\ge1}$ and
$\varphi=\Phi_1$. The generalized Euler function $\Phi_a$ and its
divisor sum appear in Cai, Fu and Zhou~\cite{Cai} and
Yang et al.~\cite[Eq.~(1.1)]{Yang}.

\begin{theorem}[Transition and commutator entries]\label{thm:arithmetic}
For $a,c\ge1$,
\begin{align*}
 T_L(a,c)&=\ind_{a\mid c}-\ind_{a+1\mid c},&
 T_L^{-1}(a,c)&=M(\lfloor c/a\rfloor),\\
 T_R(a,c)&=\ind_{a\mid c}-\ind_{c>a}\ind_{a\mid(c-1)},\\
 \Delta(a,c)&=\lfloor c/a\rfloor-\tau_{\ge a}(c),&
 \K(a,c)&=\Phi_a(c)-\Phi_a(c-1).
\end{align*}
For $a\le c$ the inverse satisfies
\[
 \K^{-1}(a,c)=1-\sum_{\substack{b\mid c\\ b>a}}
       \tau_{\ge a}(b-1)\mu(c/b).
\]
In particular, $\K(1,c)=\varphi(c)-\varphi(c-1)$ and for a prime
$p>a$ one has $\K^{-1}(a,p)=1-\tau_{\ge a}(p-1)$.
\end{theorem}
\begin{proof}
Multiplication by $Z^{-1}=I-J$ on the left subtracts the next row,
and on the right it subtracts the preceding column. Missing rows and
columns are zero. This proves both transition formulas, including the
diagonal. Since $D^{-1}(a,b)=\mu(b/a)$ for $a\mid b$ and zero otherwise,
\[
 (D^{-1}Z)(a,c)=\sum_{j\le c/a}\mu(j)=M(\lfloor c/a\rfloor).
\]
The products $DZ$ and $ZD$ count multiples and divisors, respectively,
giving $\Delta$. Next,
\[
 (DZD^{-1})(a,c)
 =\sum_{d\mid c}\mu(d)\left\lfloor\frac{c}{ad}\right\rfloor
 =\sum_{1\le j\le c/a}\ \sum_{d\mid\gcd(j,c)}\mu(d)
 =\Phi_a(c).
\]
Taking a backward column difference gives the formula for $\K$.
For the inverse, $(ZDZ^{-1})(a,b)=\tau_{\ge a}(b)-\tau_{\ge a}(b-1)$.
Right multiplication by $D^{-1}$ sends the first term to
$\ind_{c\ge a}$ by M\"obius inversion, since
$\tau_{\ge a}(b)=\sum_{d\mid b}\ind_{d\ge a}$. The second term gives
the displayed sum.
\end{proof}

\section{Integral similarity and the Jordan partition}\label{jordan}
\begin{lemma}[Leading entries]\label{band}
For $A=\Delta_N$ or $B_N$, one has $A(a,c)=0$ for $c\le 2a$ and
$A(a,2a+1)=1$ whenever the latter column exists.
\end{lemma}
\begin{proof}
For $a\le c<2a$, the only multiple of $a$ in $[a,c]$ is $a$ and
the only divisor of $c$ there is $c$. At $c=2a$ both counts are two.
For $a\ge2$ the odd integer $2a+1$ has every proper divisor at most
$(2a+1)/3<a$, whereas the interval contains two multiples of $a$.
For $a=1$ we have $\Delta_N(1,3)=3-2=1$ when $N\ge3$.
This proves the assertion for $\Delta_N$. Right multiplication by an
upper unitriangular matrix preserves each row's initial zeros and its
first nonzero entry. Apply~\eqref{eq:K-Delta}.
\end{proof}

Tsai, Bogale and Huang~\cite{Tsai} study triangular similarity over
fields using sets denoted there by $QU_n$. In our notation the matrices
in the next lemma factor as $A=SV$, where $S(i,j)=\ind_{j=f(i)}$ and
$V$ is upper unitriangular. For each $f(i)\le N$, take row $f(i)$ of
$V$ to be row $i$ of $A$ and use identity rows elsewhere. Strict
increase of $f$ allows us to replace this factorization by an integral
conjugation.

\begin{lemma}[Increasing leading positions]\label{basis}
Suppose $f:\Z_{\ge1}\to\Z_{\ge1}$ is strictly increasing and $f(i)>i$.
Let $A$ be an $N$ by $N$ integer matrix with $A(i,j)=0$ for $j<f(i)$
and $A(i,f(i))=1$ whenever $f(i)\le N$. Then $A$ is conjugate by an
upper unitriangular integer matrix to $(\mathbf 1_{j=f(i)})_{i,j\le N}$.
\end{lemma}
\begin{proof}
The arrows $i\mapsto f(i)$ within $[N]$ form disjoint directed paths,
including isolated vertices. Each vertex has at most one predecessor
and all arrows point to larger indices. For each initial vertex $s$,
set $u_s=e_s^{\mathsf T}$, the $s$th coordinate row. Along its path
define $u_{f(i)}=u_i A$. Inductively,
\[
 u_i=e_i^{\mathsf T}+\sum_{j>i}m_{ij}e_j^{\mathsf T},
 \qquad m_{ij}\in\Z.
\]
Indeed, rows indexed by $j>i$ have no entries through column $f(i)$
because $f(j)>f(i)$. At a terminal vertex $i$, all rows indexed by
$j\ge i$ vanish, so $u_i A=0$. Stacking the $u_i$ in numerical order
gives an upper unitriangular matrix $U$ with $UA=S U$, where
$S(i,j)=\mathbf 1_{j=f(i)}$. Its inverse has integer entries.
\end{proof}

The rows of $U$ are chains for right multiplication by $A$. For the
usual column action, let $v_i$ be column $i$ of $U^{-1}$. Then
$Av_{f(i)}=v_i$ whenever $f(i)\le N$ and $Av_s=0$ at each initial
vertex. Listing the columns path by path gives an integral Jordan basis.

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemmas~\ref{band} and~\ref{basis} with $f(a)=2a+1$. Iteration gives
$f^k(a)=2^k(a+1)-1$. The nonzero rows of $S_N^k$ are distinct coordinate
rows indexed by those $a$ for which $f^k(a)\le N$. Counting them gives
the rank formula. The change of basis has determinant one over every field.
\end{proof}

\begin{corollary}[Block multiplicities]\label{blocks}
Let $r_k$ be the rank in Theorem~\ref{main}. The nilpotency index of
either matrix is $m=\lfloor\log_2(N+1)\rfloor$. The number of Jordan
blocks of size exactly $k\ge1$ is
\[
 b_k=r_{k-1}-2r_k+r_{k+1}.
\]
More explicitly, there is one block of size
$1+\lfloor\log_2((N+1)/(s+1))\rfloor$ for $s=1$ and for each even $s\in[N]$.
\end{corollary}
\begin{proof}
The first zero rank occurs at $k=m$. Ordering vertices path by path
gives Jordan blocks whose sizes are the numbers of vertices on the paths.
The initial vertices are precisely $1$ and the even indices. The final
iterate on the path starting at $s$ satisfies $2^j(s+1)\le N+1$ with
$j$ maximal. Finally $r_{k-1}-r_k$ counts paths of at least $k$ vertices,
giving the difference formula.
\end{proof}

For example, in Corollary~\ref{blocks} with $N=31$ the longest path is
$1\to3\to7\to15\to31$. The ranks for $k=0,\ldots,5$ are
$31,15,7,3,1,0$, giving eight blocks of size one, four of size two,
two of size three, and one each of sizes four and five.

The blocks of $\K_N$ have eigenvalue one and the same sizes. Over a
field of characteristic zero or prime characteristic $p\ge m$ the
truncated logarithm $\log\K_N=\sum_{j=1}^{m-1}(-1)^{j-1} B_N^j/j$
has the same nilpotent partition as $B_N$. Indeed, it equals
$B_N q(B_N)$ with $q(0)=1$ (take $q=1$ if $m=1$). The second factor
is invertible and commutes with $B_N$, preserving all power ranks.

\section{Norm asymptotics and singular values}\label{norms}
We use the Frobenius norm $\|\cdot\|_F$ and the Euclidean operator
norm $\|\cdot\|_2$. Write $\sigma_1(A)\ge\cdots\ge\sigma_N(A)$ for
the singular values. All logarithms without a base are natural.
Define
\[
 C_0=\prod_p(1-2p^{-2}+p^{-3}),\qquad
 C_1=\prod_p(1-2p^{-2}).
\]
The products converge absolutely and $C_0>C_1>0$. Moreover
$C_0<1/2$, by taking just the factors at $2,3,5$. Thus
$0<2(C_0-C_1)<1$.

\begin{theorem}[Squared norms and spectral concentration]\label{norm}
For $\star\in\{F,2\}$, as $N\to\infty$,
\begin{align*}
 \|\Delta_N\|_\star^2
 &=\frac{\zeta(2)}3N^3-\frac12N^2\log^2 N+O(N^2\log N),\\
 \|B_N\|_\star^2
 &=\frac{2\zeta(2)}3(C_0-C_1)N^3+O(N^2\log^2 N).
\end{align*}
The second estimate holds also for $\K_N$. For each
$A\in\{\Delta_N,B_N,\K_N\}$ and each fixed $k\ge2$,
\[
 \sigma_k(A)\asymp_k N,\qquad
 \|A\|_F^2-\|A\|_2^2\asymp N^2,\qquad
 1-\frac{\sigma_1(A)^2}{\|A\|_F^2}\asymp N^{-1}.
\]
\end{theorem}

\subsection{A totient mean square}
For historical background on shifted arithmetic sums see
Ingham~\cite{Ingham} and Mirsky~\cite{Mirsky}. The correlation needed
here follows from Balasubramanian, Giri and Srivastav~\cite{BGS}
(Theorem~2.2 and Remark~2.4 of the preprint), with both kernels
$\mu(d)/d$, exponents $\alpha=\beta=1$ and shifts $0,1$.
We include the short argument to track the constants.

\begin{lemma}[Consecutive differences]\label{mean}
With $\varphi(0)=0$,
\[
 \sum_{n\le N}(\varphi(n)-\varphi(n-1))^2
 =\frac{2}{3}(C_0-C_1)N^3+O(N^2\log^2 N).
\]
\end{lemma}
\begin{proof}
Put $g(n)=\varphi(n)/n=\sum_{d\mid n}\mu(d)/d$ for $n\ge1$.
For $x\ge2$ and $h=0,1$, expand the product $g(n)g(n-h)$ over $2\le n\le x$.
The congruences $n\equiv0\bmod d$ and $n\equiv h\bmod e$ are compatible
exactly when $\gcd(d,e)\mid h$. If compatible, they specify one class
modulo $\operatorname{lcm}(d,e)$. Thus
\[
 \sum_{2\le n\le x}g(n)g(n-h)
 =x\!\!\sum_{\substack{d,e\le x\\\gcd(d,e)\mid h}}
 \frac{\mu(d)\mu(e)\gcd(d,e)}{d^2e^2}
 +O(\log^2 x).
\]
The error follows by summing $O(1/(de))$. For the tail, use
$\gcd(d,e)\le\sum_{t\mid d,\,t\mid e}t$ to obtain
\[
 \sum_{d>x}\sum_{e\ge1}\frac{\gcd(d,e)}{d^2e^2}
 \le\zeta(2)\sum_{t\ge1}t^{-3}\sum_{j>x/t}j^{-2}
 \ll x^{-1}.
\]
Here $\sum_{j>y}j^{-2}\ll 1/y$ for every $y>0$. The same bound holds for the tail with $e>x$. The extended series factors over primes.
A prime dividing just one of $d,e$ contributes the two terms
$-2/p^2$ in total. A prime dividing both contributes $1/p^3$ when
$h=0$ and is excluded when $h=1$. Thus $\sum_{2\le n\le x}g(n)g(n-h)=xC_h+O(\log^2 x)$.
Partial summation with weight $n(n-h)$ yields
\[
 \sum_{2\le n\le N}\varphi(n)\varphi(n-h)
 = C_h N^3/3+O(N^2\log^2 N).
\]
Expand the square and use $\varphi(N)^2\le N^2$ for the endpoint.
\end{proof}

\subsection{A rank-one approximation}
Put $u_a=1/a$ and set $v_n=n$ for $\Delta_N$ and
$v_n=\varphi(n)-\varphi(n-1)$ for $B_N$ and $\K_N$.
Lemma~\ref{remainder} keeps the dependence on individual divisors
before summing the squares.

\begin{lemma}[Remainder bound]\label{remainder}
For each matrix $A$ in Theorem~\ref{norm}, write $A=uv^{\mathsf T}+E$.
Then
\[
 \|E\|_F^2\ll N^2,\qquad |u^{\mathsf T}Ev|\ll N^2\log^2 N .
\]
\end{lemma}
\begin{proof}
For $n\ge1$ let $F_n(a)=\sum_{d\mid n}\min(1,n/(ad))$ and put $F_0=0$.
Theorem~\ref{thm:arithmetic} gives
\[
 E_{\Delta}(a,n)=-\{n/a\}-\tau_{\ge a}(n),
\]
where braces denote fractional part. The fractional part is bounded
by the term $d=1$ in $F_n$. By complementing divisors,
$\tau_{\ge a}(n)=\#\{d\mid n:d\le n/a\}\le F_n(a)$.
This also covers $a>n$, where $E_{\Delta}(a,n)=-n/a$.
For $\K_N$, use
\[
 \left|\Phi_a(n)-\frac{\varphi(n)}a\right|
 =\left|\sum_{d\mid n}\mu(d)\{n/(ad)\}\right|\le F_n(a).
\]
The column difference costs at most $F_n(a)+F_{n-1}(a)$, and the
diagonal subtracted for $B_N$ is bounded by $F_n(a)$ since $F_n(n)\ge1$.

For $y\ge1$, splitting at $a=y$ gives
$\sum_{a\ge1}\min(1,y/a)^2\ll y$. Thus the triangle inequality for the
Euclidean norm of a column gives
\[
 \|F_n\|_2\ll\sqrt n\sum_{d\mid n}d^{-1/2}.
\]
The divisor sum has bounded mean square. In fact,
\begin{align*}
 \sum_{n\le N}\left(\sum_{d\mid n}d^{-1/2}\right)^2
 &\le N\sum_{d,e\ge1}\frac{\gcd(d,e)}{(de)^{3/2}}\\
 &\le N\sum_{g\ge1}g^{-2}
         \left(\sum_{j\ge1}j^{-3/2}\right)^2\ll N,
\end{align*}
by writing $d=gi$, $e=gj$ with $g=\gcd(d,e)$. Summing the squared
column bounds proves the first estimate. Finally $F_n(a)\le\tau(n)$,
$|v_n|\le n$ and $\sum_{n\le N}\tau(n)\ll N\log N$ give
\[
 |u^{\mathsf T}Ev|\ll
 \sum_{a\le N}\frac1a\sum_{n\le N}n\bigl(\tau(n)+\tau(n-1)\bigr)
 \ll N^2\log^2 N.\qedhere
\]
\end{proof}

\begin{lemma}[Secondary term]\label{secondary}
For $A=\Delta_N$ one has
\[
 2u^{\mathsf T}Ev=-\tfrac12 N^2\log^2 N+O(N^2\log N).
\]
\end{lemma}
\begin{proof}
Write $H_d=\sum_{a\le d}1/a$, $q_d=\lfloor N/d\rfloor$.
The fractional parts cost $O(N^2 H_N)$. The divisor contribution is
\begin{align*}
 -2\sum_{n\le N}n\sum_{a\le N}\frac{\tau_{\ge a}(n)}a
 &=-2\sum_{d\le N}dH_d\sum_{m\le N/d}m\\
 &=-\sum_{d\le N}dH_d q_d(q_d+1)\\
 &=-N^2\sum_{d\le N}\frac{H_d}d+O\left(N\sum_{d\le N}H_d\right).
\end{align*}
By symmetry $\sum_{d\le N} H_d/d=H_N^2/2+O(1)$, and $H_N=\log N+O(1)$.
\end{proof}

\subsection{Proof of Theorem~\ref*{norm}}
\begin{proof}[Norm estimates and singular values]
Set $P=\|u\|_2^2\|v\|_2^2+2u^{\mathsf T}Ev$. Evaluating the bilinear
form of $A$ on the normalized $u$ and $v$ and squaring gives
\[
 P\le\|A\|_2^2\le\|A\|_F^2=P+\|E\|_F^2 .
\]
The lower estimate drops the nonnegative square
$(u^{\mathsf T}Ev)^2/(\|u\|_2^2\|v\|_2^2)$. Since
$\|u\|_2^2=\zeta(2)+O(N^{-1})$, the two expansions follow from
Lemmas~\ref{mean}--\ref{secondary} and $\sum_{n\le N}n^2=N^3/3+O(N^2)$.
In particular
\begin{equation}\label{tail}
 \sum_{j=2}^N\sigma_j(A)^2\le\|E\|_F^2\ll N^2.
\end{equation}

For a matching lower bound fix $k\ge2$, set $L=\lfloor N/(8k)\rfloor$
and assume $L\ge1$. For $i=k,\ldots,2k-1$ take row and column sets
\[
 R_i=\{a:2iL<a\le(2i+1)L\},\qquad
 C_i=\{c:(4i+2)L<c\le(4i+4)L,\ c\ \text{odd}\}.
\]
Each has $L$ elements. If $a\in R_i$ and $c\in C_i$, then $2a<c<3a$
because $i\ge2$. Oddness gives $\Delta_N(a,c)=1$ and
$\Phi_a(c)-\Phi_a(c-1)=2-1=1$. If $a\in R_i$ and $c\in C_j$
with $j<i$, then $a<c<2a$ since all selected columns exceed every
selected row. Hence these entries vanish for all three matrices.
On all selected rectangles $c/a<4$, so the entries are uniformly bounded
by Theorem~\ref{thm:arithmetic}.

Let $X,Y$ have as columns the normalized indicators of $R_i,C_i$,
respectively. Each has orthonormal columns. The matrix
$L^{-1}X^{\mathsf T}AY$ is upper triangular with diagonal one and
bounded entries. Its determinant is one and its largest singular
value is $O_k(1)$, so its least singular value is bounded below by
a positive constant depending only on $k$. On the $k$-dimensional
range of $Y$ we therefore have $\|Az\|_2\gg_k L\|z\|_2$.
The variational characterization gives $\sigma_k(A)\gg_k N$.
Together with~\eqref{tail} this proves the singular value bounds.
Taking $k=2$ and dividing the resulting two-sided tail estimate by
$\|A\|_F^2\asymp N^3$ proves the last assertion.
\end{proof}

\section{Unitary divisibility inside divisibility}\label{sec:tower}
Write $a\un c$ when $a\mid c$ and $\gcd(a,c/a)=1$. Let
$W(a,c)=\ind_{a\un c}$ on $[N]$. In this section we study
\[
 \Du=WD-DW,\qquad \Bu=WDW^{-1}D^{-1}-I .
\]
The superscript $*$ marks the unitary order.
Bordell\`es~\cite[p.~5]{Bordelles} studies the unitary analogue of
Redheffer's matrix obtained by replacing the first column of $W$ with
ones. Its characteristic polynomial involves the count $D_r^*(m)$ of
ordered factorizations of $m$ into $r$ pairwise coprime factors greater
than one. We show that the entry of $(\Bu)^r$ at $(a,c)$ is precisely
$D_r^*(c/a)$ when $a\un c$ and $c/a$ is powerful, and vanishes otherwise.

\subsection{Ordered partitions of prime powers}
Call a positive integer \emph{powerful} if every prime dividing it occurs to
exponent at least two. Let $\omega(m)$ count the distinct prime divisors
of $m$, and let $\left\{\begin{smallmatrix}s\\r\end{smallmatrix}\right\}$
denote a Stirling number of the second kind.

Each ordered factorization counted by $D_r^*(m)$ assigns the full
power of each prime dividing $m$ to one of $r$ nonempty blocks.
The Stirling number in~\eqref{unitpower} counts the underlying
partitions, and the factor $r!$ orders their blocks.

A step in the multiplicative case will adjoin entire prime powers.
In the additive case, later steps may increase exponents already present.
This distinction accounts for the different behaviour in finite
characteristic.

\begin{theorem}[Entries and multiplicative powers]\label{unitformula}
For $a\mid c$, write $c=\prod_{q\mid c}q^{e_q}$, with $q$ prime, and
let $T=\{q:q\mid c,\ q\nmid a\}$. Then
\begin{equation}\label{unitdelta}
 \Du(a,c)=\prod_{q\in T}(e_q+1)-2^{|T|}.
\end{equation}
For $a\nmid c$ one has $\Du(a,c)=0$. For every $r\ge1$,
\begin{equation}\label{unitpower}
 (\Bu)^r(a,c)=
 \begin{cases}
 r!\left\{\begin{matrix}\omega(c/a)\\r\end{matrix}\right\}
 &\text{if }a\un c,\ c/a>1\text{ and }c/a\text{ is powerful},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
For $WD$ the intermediate integer is $ad$ with $d\mid c/a$ and
$\gcd(a,d)=1$. Each prime of $T$ permits $e_q+1$ choices, and
the exponents of primes dividing $a$ are fixed. For $DW$ the intermediate
integer must contain the full powers in $c$ of all primes dividing $a$.
For each remaining prime it contains either its full power or none.
Subtracting proves~\eqref{unitdelta}.

The divisors of $c$ form a product of exponent chains. Restricting to
this set preserves products and inverses, since it contains every
divisor of each of its elements. The restrictions of $D$ and $W$ are
tensor products of their one-prime matrices. On an exponent chain
$0,\ldots,e$ these are the upper triangular all-ones matrix $Z_e$
and $W_e=I+H$, where $H=\sum_{j=1}^e E_{0j}$. Since $H^2=0$,
$W_e^{-1}=I-H$. Multiplying gives
\[
 W_eZ_eW_e^{-1}Z_e^{-1}=I+\sum_{j=2}^e E_{0j}.
\]
Indeed the excess over $Z_e$ in $W_eZ_eW_e^{-1}$ is confined to
row zero and equals $\max(j-1,0)$ in column $j$. Taking the backward
difference gives the identity.

Consequently a step of $\Bu$ adjoins a nonempty collection of new
prime powers of exponent at least two, leaving old exponents fixed.
Thus $a\un c$ along any path from $a$ to $c$. Each step has
weight one. A path with $r$ steps is therefore an ordered
partition of the prime powers of $c/a$ into $r$ nonempty blocks, giving~\eqref{unitpower}.
\end{proof}

Let $p_j$ be the $j$th prime and define
\[
 t(N)=\max\{r\ge0:(p_1\cdots p_r)^2\le N\}.
\]
The empty product equals one. In the notation of Snellman~\cite[Lemma~6.2]{Snellman},
$t(N)=\ell(\lfloor\sqrt N\rfloor)$, where $\ell(x)$ is the maximum
number of pairwise coprime prime powers greater than one with product
at most $x$.

\begin{corollary}[Nilpotency in different characteristics]\label{unitindex}
Over any nonzero commutative ring with identity, both indices are at
most $1+t(N)$, with equality for both whenever $t(N)!$ is nonzero
in the ring. In particular equality holds in characteristic zero.
Over any field of prime characteristic $p$,
\[
 \idx\Bu=\min\{p,1+t(N)\}.
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{unitformula}, each nonzero step introduces
at least one new prime whose square divides the endpoint. An $r$-step
path thus requires an endpoint at least $(p_1\cdots p_r)^2$.
At this smallest endpoint a path from one must adjoin exactly one
prime square at each step, with weight one. Both $r$th powers have
entry $r!$ there, including $r=0$ with the identity convention.
Taking $r=t(N)$ proves the first assertion. In characteristic $p$,
\eqref{unitpower} gives $(\Bu)^p=0$, and the same witness with
$r=\min\{p-1,t(N)\}$ proves the matching lower bound.
\end{proof}

\subsection{Additive powers in positive characteristic}
At an endpoint supported on exactly $r$ primes, the $r$th additive
power has a useful description as a permanent.

\begin{proposition}[An additive entry formula]\label{perm}
Let $r\ge1$ and $c=\prod_{j=1}^r q_j^{e_j}\le N$, where the $q_j$
are distinct primes and $e_j\ge2$. Then
\[
 (\Du)^r(1,c)=
 \sum_{\pi\in\mathfrak S_r}\ \prod_{i=1}^r
 \binom{e_{\pi(i)}+r-i-1}{e_{\pi(i)}-2}.
\]
\end{proposition}
\begin{proof}
There are exactly $r$ available primes for $r$ steps. At step $i$
exactly one new prime must appear. If it enters with exponent $b\ge2$,
\eqref{unitdelta} gives weight $b-1$, independent of the changes to
older primes. For a prime with final exponent $e$, there are $k=r-i$
later steps in which its exponent may increase by any nonnegative
amount. Its total weighted contribution for this position is
\[
 [x^e]\left(\sum_{b\ge2}(b-1)x^b\right)(1-x)^{-k}
 =[x^{e-2}](1-x)^{-k-2}=\binom{e+k-1}{e-2}.
\]
Once the order of introduction is fixed these choices are independent.
Every intermediate product divides $c$, so truncation removes none.
Multiplication and summation over the orders prove the formula.
\end{proof}

\subsection{The first nonzero column of an additive power}
Fix a prime $p$ and work over $\mathbb F_p$. Let $m_p(r)$ be the least
$c$ for which $(\Delta_c^*)^r(a,c)\ne0$ for some $a\mid c$, with
$m_p(r)=\infty$ if no such column exists. In particular $m_p(0)=1$.
Every intermediate integer on a path ending at $c$ divides $c$, so
the entry is unchanged by enlarging the truncation. Consequently
\begin{equation}\label{threshold}
 \idx\Du=1+\max\{r\ge0:m_p(r)\le N\}.
\end{equation}
The same index holds over any field of characteristic $p$.

Put $P_r=\prod_{s=1}^r p_s$ and define
\[
 L_p(r)=\prod_{s=1}^r p_s^{\,2+\lfloor(r-s)/(p-1)\rfloor}.
\]
To obtain the exponents, take the first $r$ terms of the sequence
$2,3,4,\ldots$ with each integer repeated $p-1$ times, and reverse
their order.

\begin{theorem}[Growth in prime characteristic]\label{modp}
For every prime $p$ and every $r\ge1$,
\begin{equation}\label{thresholdbounds}
 L_p(r)\le m_p(r)\le P_r^{\,r+1}.
\end{equation}
For fixed $p$, as $N\to\infty$, the index of $\Bu$ stabilizes at $p$
and
\[
 \idx\Du\asymp_p\sqrt{\frac{\log N}{\log\log N}}.
\]
In characteristic two, $m_2(r)=L_2(r)$ and hence
\[
 \idx\Du
 =1+\max\left\{r\ge0:\prod_{s=1}^r p_s^{\,r+2-s}\le N\right\}
 \sim 2\sqrt{\frac{\log N}{\log\log N}}.
\]
\end{theorem}

\begin{proof}
\emph{Constructing a nonzero entry.}
Consider the $r$ integer columns
\[
 v_j=\left(\binom{k+j}{j-1}\right)_{0\le k<r},
 \qquad 1\le j\le r.
\]
Their determinant is one. Indeed, over $\Q$ column $j$ evaluates a
polynomial of degree $j-1$ with leading coefficient $1/(j-1)!$.
The Vandermonde determinant on $0,\ldots,r-1$ is
$\prod_{j=1}^r(j-1)!$, cancelling the product of the denominators.
The integer determinant therefore remains one modulo every prime.

Given $j_1,\ldots,j_r\in[r]$, take $c=\prod_{s=1}^r p_s^{j_s+1}$.
Reindexing the steps in Proposition~\ref{perm} by $k=r-i$ gives
\[
 (\Delta_c^*)^r(1,c)=\operatorname{per}(v_{j_1},\ldots,v_{j_r}),
\]
where the permanent sums over permutations without signs.
The indices may repeat since distinct primes may have equal exponents.
If all these permanents vanished, multilinearity in the columns and
the basis property would force every $r$ by $r$ permanent to vanish.
The identity matrix has permanent one. Thus some $c\le P_r^{r+1}$
works. In characteristic two the permanent equals the determinant.
Taking $j_s=r+1-s$ reverses the basis columns and gives a nonzero
entry at $c=L_2(r)$.

\smallskip
\noindent\emph{Restricting repeated exponents.}
Take $c=m_p(r)$ and choose $a$ with $(\Delta_c^*)^r(a,c)\ne0$.
Call a prime new if it divides $c$ but does not divide $a$.
We claim that no $p$ new primes have the same exponent in $c$.

Suppose that $q_1,\ldots,q_p$ are such primes, all of exponent $e$.
Expand the entry as a sum over chains
\[
 a=d_0\mid d_1\mid\cdots\mid d_r=c,
 \qquad
 w(d_0,\ldots,d_r)=\prod_{i=1}^r\Delta_c^*(d_{i-1},d_i).
\]
Cyclically permute the $p$ exponent coordinates at every vertex.
This preserves divisibility, fixes both endpoints and preserves the
weight by~\eqref{unitdelta}. Each nonfixed orbit consists of $p$
chains, so its contribution vanishes in $\mathbb F_p$.

In a fixed chain the $p$ exponents agree at every vertex. Deleting
the coordinates of $q_2,\ldots,q_p$ gives a bijection from fixed
chains to chains from $a$ to
\[
 c'=\frac{c}{(q_2\cdots q_p)^e}.
\]
The inverse copies the exponent of $q_1$ at each vertex. At the step
where these primes first appear, let $b$ be their common exponent.
Their factors in the two terms of~\eqref{unitdelta} are $(b+1)^p$
and $2^p$, respectively. Modulo $p$ these equal $b+1$ and $2$, the
factors for $q_1$ alone. At every other step the deleted primes
contribute to neither term. Thus
\[
 (\Delta_c^*)^r(a,c)=(\Delta_{c'}^*)^r(a,c')\quad\text{in }\mathbb F_p.
\]
Since $c'<c$, this contradicts minimality and proves the claim.

At least one chain has nonzero weight. At each step some prime must
enter with exponent at least two, since otherwise the two terms
of~\eqref{unitdelta} agree. This gives $r$ distinct new primes with
final exponents at least two. List these exponents as
$e_1\ge\cdots\ge e_r$. The multiplicity bound gives
$e_s\ge2+\lfloor(r-s)/(p-1)\rfloor$. Pairing the largest exponents
with the smallest primes minimizes the product, since
$x^u y^v\le x^v y^u$ for $x\le y$ positive and $u\ge v$.
Hence $c\ge\prod_{s=1}^r p_s^{e_s}\ge L_p(r)$.
Together with the construction this proves~\eqref{thresholdbounds}
and the exact formula in characteristic two.

\smallskip
\noindent\emph{Growth of the index.}
The prime number theorem $p_s\sim s\log s$~\cite[Eq.~27.12.1]{DLMF}
gives $\log P_r\sim r\log r$. For fixed $p$,
\[
 \log L_p(r)
 =\frac{1}{p-1}\sum_{j=1}^{r-1}\log P_j+O(\log P_r)
 \sim\frac{r^2\log r}{2(p-1)}.
\]
Indeed, $\log p_s$ occurs $r-s$ times in the sum, and rounding each
exponent changes it by a bounded amount. The upper bound in~\eqref{thresholdbounds} has logarithm asymptotic to $r^2\log r$.
To invert these estimates, put $R=\sqrt{\log N/\log\log N}$.
For every fixed $t>0$ and $r=\lfloor tR\rfloor$ we have
$r^2\log r\sim(t^2/2)\log N$. Thus $m_p(r)\le N$ eventually for
$t<\sqrt2$, and $m_p(r)>N$ eventually for $t>2\sqrt{p-1}$.
The thresholds increase strictly. Indeed, expanding
$(\Du)^r=(\Du)^{r-1}\Du$ and using the zero diagonal shows that a
nonzero column requires a nonzero column of the preceding power at
a smaller index. Equation~\eqref{threshold} now gives the asserted order.
For $p=2$ we have $\log m_2(\lfloor tR\rfloor)/\log N\to t^2/4$.
Taking $t$ on either side of $2$ gives $\idx\Du/R\to2$. Corollary~\ref{unitindex} gives the assertion for $\Bu$.
\end{proof}

\section{Further questions}
\begin{problem}[Rational similarity for unitary divisibility]\label{question:sizes}
Determine the set of $N$ for which $\Du$ and $\Bu$ are similar over
$\Q$. In particular, does similarity occur for arbitrarily large $N$?
\end{problem}
\begin{problem}[Least endpoints in odd characteristic]\label{question:growth}
For a fixed odd prime $p$, determine $m_p(r)$. In particular, does
\[
 \lim_{r\to\infty}\frac{\log m_p(r)}{r^2\log r}
\]
exist? By Theorem~\ref{modp}, any such limit belongs to
$[1/(2(p-1)),1]$.
\end{problem}
\begin{problem}[Flatness and linear extensions]\label{question:flat}
Characterize flat pairs when $Q$ is a finite Boolean lattice or a
product of chains. For a fixed nonempty finite $P$ over $\Z$, compare
the minima of $\idx\Delta(P,L)$ and $\idx B(P,L)$ over all linear
extensions $L$. Theorem~\ref{thm:flatness} characterizes when both
minima are one, while Proposition~\ref{six} concerns a fixed labelling.
\end{problem}

\end{document}